\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Gaussian-centre and boost budgets for reflected transition spectra},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{Tr}}
\title{Gaussian-centre and boost budgets for reflected transition spectra}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a bounded finite Hermitian transition model with Gaussian area preparation and reflected Boltzmann amplitudes, we characterize the information in complete signed directional gap spectra and sampled reflected overlaps. Arbitrary finite prescribed menus can fail to determine a reflected gap bin on a common positive grid chosen after the menu. On a given grid, an exact shifted-centre identity and a row-span criterion characterize recovery, including fixed-design Lipschitz stability. On a known equispaced $N$-level grid the optimized full-vector budgets are $3m+p\ge N$ for $m$ centres and $p$ target boosts, and $4m+p\ge N+1$ when full reflected curves are also supplied at every other centre. These are statements about the finite transition interface, not gravitational source realization or state gluing.
\end{abstract}

\section{The reflected transition interface}
In Chandrasekaran's null-cone quantization proposal \cite{ch}, the Gaussian preparation in Eq.~(5.38) weights the amplitude associated with a dimensionless area $s=\mathcal A/(4G_N\hbar)$ by
\[
 w_s(c)=e^{-s/2}\sqrt{f_c(s)},\qquad
 f_c(s)=e^{-(s-c)^2/(2\sigma^2)} .
\]
Here $c$ is the area centre and $\sigma>0$ is its width. Appendix E.2, Eqs.~(E.12)--(E.13), expresses the reflected amplitude of a transition $i\to j$ using the weights at both endpoints: the right amplitude contains $w_{s_i}$ and the left amplitude contains $-w_{s_j}$ multiplying the same shear matrix element. Their relative boost introduces frequency $(s_j-s_i)/(2\pi)$. In particular, the minus sign and the square root of the Gaussian are at amplitude level. The full gravitational prescription additionally requires physical sources, the reduced action, and matching and gluing; its Sec.~7.1 asks about uniqueness of the full state. We retain only the stated transition-weight interface and ask an exact inverse question at that level.

Fix $S,\sigma,B>0$ and a finite list of distinct known areas $s_i\in(0,S)$, $1\le i\le N$, with diagonal area operator $A=\operatorname{diag}(s_i)$. The unknown is one Hermitian matrix $H=H^*$ with $\|H\|_{\rm op}\le B$ and no dependence on the measurement settings. Keep the width $\sigma$ fixed at all centres. Define $W(c)=\operatorname{diag}(w_{s_i}(c))$ and the right and left amplitudes as actual matrices,
\[
 M_R(c)=HW(c),\qquad M_L(c)=-W(c)H.
\]
Their entries are exactly those of (E.12), including the case of a vanishing transition, since
\[
 (M_L)_{ji}=-e^{-(s_j-s_i)/2}
 \sqrt{f_c(s_j)/f_c(s_i)}\,(M_R)_{ji}.
\]
We use the matrix Hilbert space with inner product $\langle X,Y\rangle=\tr(X^*Y)$. The gap projection $E_D$ keeps just the coordinates $(j,i)$ with $s_j-s_i=D$. The boost $U_\eta X=e^{i\eta A/(2\pi)}Xe^{-i\eta A/(2\pi)}$ is unitary in this space. Thus the complete signed right and left directional masses, and the positive reflected weights, are
\begin{align}
 R_D(c)&=\|E_DM_R(c)\|^2
     =\sum_{s_j-s_i=D}w_{s_i}(c)^2|H_{ji}|^2,\\
 L_D(c)&=\|E_DM_L(c)\|^2
     =\sum_{s_j-s_i=D}w_{s_j}(c)^2|H_{ji}|^2,\\
 C_D(c)&=-\langle M_L(c),E_DM_R(c)\rangle
     =\sum_{s_j-s_i=D}w_{s_i}(c)w_{s_j}(c)|H_{ji}|^2.
\end{align}
Empty sums are zero. In particular these weights come from actual vectors and meet their Gram positivity constraints, rather than being freely assigned coefficients. Hermiticity and index reversal give $L_D=R_{-D}$ and $C_D=C_{-D}\ge0$. The reflected overlap is real and equals
\begin{equation}
 G(c,\eta)=\langle M_L(c),U_\eta M_R(c)\rangle
 =-C_0(c)-2\sum_{D>0} C_D(c)\cos(\eta D/(2\pi)).
 \label{eq:G}
\end{equation}
The factor of two reflects the two ordered transitions on an off-diagonal edge. In this paper the directional record is the complete distribution over signed \emph{area differences}, not a record resolved jointly in the starting and ending area.

The target at $c_0$ is the positive reflected vector, or its bin sum $C_J(c_0)=\sum_{D\in J}C_D(c_0)$ for a prescribed positive-gap bin $J\subset(0,S)$. First we show why prescribing a menu without a known grid can fail; then we characterize recovery on a fixed known grid.

\section{Exact shifted-centre recovery}
Write
\[
 K(s,c)=w_s(c)^2=e^{-s-(s-c)^2/(2\sigma^2)}.
\]
At an upward gap $D>0$, completing the square gives
\begin{align}
 K(s+D,c)&=e^{-D}K(s,c-D),\\
 w_s(c)w_{s+D}(c)
 &=e^{-D/2-D^2/(8\sigma^2)}K(s,c-D/2).
\end{align}
The same squared matrix element occurs in both ordered directions. Summation consequently yields the exact identities
\begin{align}
 R_{-D}(c)&=L_D(c)=e^{-D}R_D(c-D),\label{eq:directionshift}\\
 C_D(c)&=e^{-D/2-D^2/(8\sigma^2)}R_D(c-D/2)\label{eq:forwardshift}\\
       &=e^{D/2-D^2/(8\sigma^2)}R_{-D}(c+D/2).
 \label{eq:shift}
\end{align}
For $D=0$ the three coefficients coincide. Hence at a given known gap $D$ a directional measurement at the shifted centre $c-D/2$ (or the reverse measurement at $c+D/2$) determines the reflected coefficient exactly, provided the appropriate centre is legal. A finite known grid therefore admits a gap-dependent finite design when the necessary shifts are permitted. This differs from prescribing one finite menu without using the grid.

For a source-independent preparation normalization $Z(c)=\tr W(c)^2$, the normalized masses are obtained by dividing by $Z(c)>0$. In that case the first recovery formula for $C_D(c)/Z(c)$ uses $R_D(c-D/2)/Z(c-D/2)$ with the additional known factor $Z(c-D/2)/Z(c)$. Likewise, source-direction normalization can be undone if the corresponding total norms are also supplied. All equality claims below are on the unnormalized records, and hence preserve these normalizations as well.

Two cases explain the origin of the obstruction. If the starting area for the positive-gap transitions is known and fixed, then the ratio $w_{s+D}(c)/w_s(c)$ is constant within that group, so $C_D(c)$ follows from $R_D(c)$. If the Gaussian filter is removed, the ratio equals $e^{-D/2}$ regardless of the starting area. The combination of mixed starting areas and a finite-width Gaussian matters.

\section{A null direction for each allowed gap}
Let $c_0,\ldots,c_{m-1}$ be any prescribed distinct centres, $m\ge1$. Given $D\in(0,S)$, define the set of distinct real arguments
\begin{equation}
 \mathcal U_D=\{c_l:0\le l<m\}\cup
 \{c_l-D:0\le l<m\}\cup
 \{c_l-D/2:1\le l<m\}.
 \label{eq:U}
\end{equation}
These are the kernel arguments relevant to the directional masses at all centres and the reflected coefficient at every centre except $c_0$. The shifts need not be themselves legal measurements: they are only algebraic arguments. The target argument $z_D=c_0-D/2$ is not in $\mathcal U_D$ except when $D=2|c_l-c_0|$ for some $l\ne0$. Indeed equality with $c_l$ requires $D=2(c_0-c_l)>0$, equality with $c_l-D$ requires $D=2(c_l-c_0)>0$, and equality with $c_l-D/2$ would require $c_l=c_0$. Only finitely many positive gaps are excluded.

\begin{lemma}\label{lem:null}
For any nonexcluded $D\in(0,S)$, there are at most $3m$ disjoint edges with lower areas $s_j$ and upper areas $s_j+D$ in $(0,S)$, and a real signed perturbation $t_j$ of their squared matrix elements, such that
\[
 \sum_jt_jK(s_j,u)=0\quad (u\in\mathcal U_D),\qquad
 \sum_jt_jK(s_j,z_D)\ne0 .
\]
For finitely many gap groups all vertices can be chosen distinct.
\end{lemma}
\begin{proof}
Let $M=|\mathcal U_D|\le3m-1$. Choose $M+1$ arithmetic starts $s_j=a+jh$, $j=0,\ldots,M$, where $h>0$ is so small that $Mh<\min(D,S-D)$. This permits $a$ in the open interval $(0,S-D-Mh)$ and forces all starts and their endpoints to be distinct. Additional avoidance of any given finite list of prior vertices removes only finitely many choices of $a$, so a legal choice remains.

Define the real polynomial
\[
 P_D(Z)=\prod_{u\in\mathcal U_D}(Z-e^{hu/\sigma^2})
       =\sum_{j=0}^{M}p_jZ^j,
 \qquad t_j=p_j e^{s_j+s_j^2/(2\sigma^2)} .
\]
Use the exact factorization
\[
 K(s,c)= e^{-s-s^2/(2\sigma^2)}
          e^{-c^2/(2\sigma^2)}e^{sc/\sigma^2}.
\]
Then
\[
 \sum_{j=0}^{M}t_jK(s_j,c)
    =e^{-c^2/(2\sigma^2)+ac/\sigma^2}P_D(e^{hc/\sigma^2}).
\]
Every $u\in\mathcal U_D$ gives a root. At $z_D\notin\mathcal U_D$ the strict monotonicity of the real exponential implies nonvanishing. This also treats coinciding shifted constraint arguments because the root set is de-duplicated. The finite avoidance of prior vertices proves the final assertion.
\end{proof}
By \eqref{eq:directionshift}--\eqref{eq:shift}, the perturbation from Lemma~\ref{lem:null} vanishes in the signed directional masses at every centre and in both reflected gap coefficients at every non-target centre. Its positive reflected target change is the nonzero scalar
\begin{equation}
 a_D=e^{-D/2-D^2/(8\sigma^2)}\sum_j t_jK(s_j,z_D).
 \label{eq:a}
\end{equation}
We record the general evaluation fact used below. For any equally many distinct starts and distinct arguments, the kernel evaluation matrix is nonsingular: after removing positive row and column factors it is $(e^{s_j u_i/\sigma^2})$. A nonzero linear combination of $n$ exponentials with distinct real exponents has at most $n-1$ distinct real zeros. Discard zero coefficients. For the induction, divide by the exponential with smallest exponent and differentiate; the derivative is a nonzero sum with one fewer term. Rolle's theorem gives the required reduction. This proves square nonsingularity, and the signed maximal minors provide an equivalent null direction. The arithmetic-start formula also controls the disjoint placement.

\section{Finite-centre and finite-boost nonidentifiability}
\begin{theorem}\label{thm:alias}
Fix $S,\sigma,B>0$, a nonempty prescribed menu of distinct legal centres $c_0,\ldots,c_{m-1}$, and a bin $J\subset(0,S)$ such that it and its complement each contain an open interval. Fix any finite list of target-centre boosts, augmenting the list by $0$ if missing (let its length be $L$). There is a common finite distinct area spectrum in $(0,S)$ of at most $6m(L+1)$ levels, and two real symmetric matrices $H_\pm$ with $\|H_\pm\|_{\rm op}<B$, having
\begin{enumerate}
 \item identical full signed directional masses $R_D,L_D$ at all measured centres;
 \item identical $G(c_0,\eta)$ at every prescribed boost (including zero), and identical $G(c_l,\eta)$ for every real $\eta$ at all $l\ne0$;
 \item different $C_J(c_0)$.
\end{enumerate}
The area grid, Gaussian widths and centres, and preparation normalization are common and fixed across the two models. All transition matrices are independent of the measurement settings. The grid may depend on the prescribed menu; no minimum level spacing is imposed.
\end{theorem}
\begin{proof}
Write the finite list as $\eta_1,\ldots,\eta_L$ (repetitions and negative tags are harmless) and put
\[
 v(D)=(\cos(\eta_lD/(2\pi)))_{l=1}^L\in\R^L.
\]
Choose $D_*$ in an open subinterval of $J$ after deleting the finitely many excluded gaps of Lemma~\ref{lem:null}. Let $V$ be the span of $v(D)$ for $D$ in an open exterior gap interval, again excluding the finite list. If a real linear functional $b$ annihilates $V$, the real analytic function $D\mapsto b\cdot v(D)$ vanishes on a nonempty open interval and hence identically. In particular $b\cdot v(D_*)=0$. Thus $v(D_*)\in V$, by finite-dimensional linear algebra. Choose a basis of $V$ from distinct exterior gaps $D_1,\ldots,D_r$, $1\le r\le L$, giving
\begin{equation}
 v(D_*)=\sum_{k=1}^r\beta_k v(D_k),\qquad \sum_{k=1}^r\beta_k=1 .
 \label{eq:span}
\end{equation}
The second identity follows from the zero-tag coordinate. No sign or uniform magnitude constraint on the coefficients is needed.

For each of the $r+1$ distinct gap groups build the edges of Lemma~\ref{lem:null}, avoiding all previously used vertices. Give the target group the signed edge-square perturbation $t_j/a_{D_*}$ and give exterior group $k$ the perturbation $-\beta_k t_j/a_{D_k}$, with each group's $t_j$ and $a_D$ from the lemma and \eqref{eq:a}. Denote the combined edge perturbation by $u_e$. It changes the positive reflected target coefficient by $1$ at $D_*$ and by $-\beta_k$ at $D_k$, and creates no other gap coefficients. Each group's directional perturbations vanish at all measured centres. All reflected coefficients vanish individually at other centres, and by symmetry this holds for both signs. At $c_0$, \eqref{eq:G} and \eqref{eq:span} cancel every prescribed boost, including zero. Only $D_*$ is in the target bin, so the linear bin change is $1$.

To realize this signed direction by actual Hermitian matrices, let
\[
 U=\max_e|u_e|>0,\qquad
 \lambda=\frac{B^2}{4U},\qquad q_e^\pm=\frac{B^2}{2}\pm\lambda u_e.
\]
Each $q_e^\pm$ lies in $[B^2/4,3B^2/4]$. Assign to every unordered edge $e$ the positive real off-diagonal entry $\sqrt{q_e^\pm}$ in both directions of $H_\pm$, and set all other entries, including the diagonal, to zero. Because all vertices are disjoint this is a direct sum of $2\times2$ blocks, each with eigenvalues $\pm\sqrt{q_e^\pm}$. Thus $\|H_\pm\|_{\rm op}\le\sqrt3 B/2<B$. All possible non-edge contributions are identically zero, even if their geometric gap happens to coincide with an active gap.

The measured coefficients defined by the actual amplitudes in Section 1 are linear in the edge squares. The two-world difference is $2\lambda$ times the constructed null perturbation. Consequently all the required records agree exactly. The target difference is \mbox{$C_J^+(c_0)-C_J^-(c_0)=2\lambda>0$}. Positive directional masses sum to the same total in each world; the analogous signed record includes all negative and zero frequencies as well, so all norms and known normalization factors agree. Each group uses at most $3m$ edges and hence $6m$ vertices, proving the size bound. 
\end{proof}

A deterministic estimator of the bin on this exact common record must have error at least $\lambda$ in one world. This is a strictly positive number for the given menu and chosen spectrum, not a uniform lower bound over menus. If the target is the signed cross-overlap instead of $C_J$, the difference reverses sign; if both gap signs are included in a symmetric bin, it doubles in magnitude. When the sole target boost is zero, one exterior gap is sufficient and its coefficient in \eqref{eq:span} is exactly one. No inference about noisy minimax rates depends on these observations.

\section{The exact finite-menu criterion on a given grid}
Now suppose the grid is fixed \emph{before} the design. We distinguish two observation contracts. Both give the complete signed directional masses at $m\ge1$ distinct legal centres in $(0,S)$ including $c_0$, and $p\ge0$ target-centre boost scalars. Contract A gives no further data. Contract B also supplies $G(c_l,\eta)$ for every $l\ne0$ as a full curve (it suffices to know it on a nonempty open interval). A zero boost counts as one scalar if given; unlike Theorem~\ref{thm:alias}, no augmentation is made.

For each attained positive gap $D$ define $I_D=\{i:s_i+D\text{ is a grid level}\}$ and $n_D=|I_D|$. Write $q_{D,i}=|H_{ji}|^2$ when $s_j=s_i+D$, and
\[
 r_D(u)=\sum_{i\in I_D}q_{D,i}K(s_i,u),\qquad
 z_D=c_0-D/2,\qquad \rho_D=e^{-D/2-D^2/(8\sigma^2)}.
\]
In particular $C_D(c_0)=\rho_D r_D(z_D)$. Each unordered off-diagonal pair occurs at precisely one positive gap, though distinct pairs can share vertices.

The zero coefficient is already directional. A finite family of cosine functions at distinct positive frequencies is linearly independent on any open interval: if a combination vanishes there, analyticity implies vanishing everywhere, and the even derivatives at zero give a Vandermonde matrix in the distinct squared frequencies. Consequently each full non-target reflected curve in contract B gives the individual positive coefficients at that centre. In fact the evaluation vectors on any open interval span the whole coefficient space by the same independence argument, so finitely many distinct evaluation points suffice. This last observation avoids differentiating noisy curves.

By the shift formulas the available rows before the target boosts are exactly $r_D(u)$ at the following distinct arguments (coincident arguments counted just once):
\[
 U_D^{\mathrm A}=\{c_l,c_l-D:0\le l<m\},\qquad
 U_D^{\mathrm B}=U_D^{\mathrm A}\cup\{c_l-D/2:1\le l<m\}.
\]
As before, these are algebraic arguments and need not be legal centres. The exponential evaluation lemma proved above applies directly: the target row belongs to the row span precisely when
\begin{equation}
 z_D\in U_D^X\quad\text{or}\quad |U_D^X|\ge n_D,
 \qquad X\in\{\mathrm A,\mathrm B\}.
 \label{eq:resolved}
\end{equation}
Indeed, a hit is a repeated row. If at least $n_D$ arguments are distinct, $n_D$ rows span the space by the square nonsingularity lemma; otherwise appending the distinct target and selecting $|U_D^X|+1$ columns yields an independent appended row. Call the positive gaps satisfying \eqref{eq:resolved} resolved, and denote the remaining set by $\mathcal V$, of size $u$. At each unresolved gap a real signed edge direction $t_D$ exists which annihilates the measured rows and has $\rho_D\sum_i(t_D)_iK(s_i,z_D)=1$, by row-span separation. Such directions can be combined independently across gaps since their edge variables are disjoint.

\newpage
\begin{theorem}[Fixed-menu criterion and stability]\label{thm:rank}
Let $V$ be the $p\times u$ matrix
\[
 V_{lD}=\cos(\eta_l D/(2\pi)),\qquad D\in\mathcal V .
\]
The complete positive reflected vector at $c_0$ is identifiable if and only if $\operatorname{rank}V=u$. For any fixed real weights $b_D$, the scalar $\sum_{D>0}b_D C_D(c_0)$ is identifiable if and only if $(b_D)_{D\in\mathcal V}$ belongs to the real row span of $V$. This includes any positive-gap bin. For an identifiable target the inverse is Lipschitz for a fixed grid and design in absolute deterministic data error, using a sup norm on the supplied full curves. No uniform constant over grids or designs is asserted.
\end{theorem}
\begin{proof}
Recover all resolved coefficients by their row combinations, subtract their contributions and the known zero-gap contribution from \eqref{eq:G} at the measured target boosts, and divide by $-2$. The remaining data equal $Vx$, with $x=(C_D(c_0))_{D\in\mathcal V}$. The rank and row-span conditions imply sufficiency, including the empty matrix cases.

For necessity, let $h\ne0$ lie in $\ker V$; for a failed scalar row-span condition choose it so that $\sum_{D\in\mathcal V} b_Dh_D\ne0$. Form the global unordered-edge direction $v_{D,i}=h_D(t_D)_i$ on unresolved gaps and zero elsewhere. The shared vertices do not prevent realization by an actual bounded Hermitian matrix: put
\[
 q_*=(B/(4N))^2,\qquad
 \epsilon=\frac{q_*}{2\max_{D,i}|v_{D,i}|},\qquad
 q_{D,i}^{\pm}=q_*\pm\epsilon v_{D,i}.
\]
Assign $\sqrt{q_{D,i}^\pm}$ to both ordered entries of every unordered edge, including those with zero perturbation; use zero diagonals. Every square is in $[q_*/2,3q_*/2]$. The real symmetric matrices have maximum absolute row sum at most $(N-1)\sqrt{3q_*/2}<B$, which bounds their operator norms (evaluate an eigenvector at a largest coordinate). All measured quantities depend linearly on these squares. Thus the two actual matrices have identical records in the stated contract and target difference $2\epsilon h$ on unresolved coordinates, or $2\epsilon\sum_D b_Dh_D$ for the scalar. The difference gives a strictly positive half-separation lower bound on deterministic risk for the fixed alias. All normalization totals agree.

For stability on the identified directions, every recovery step is a finite linear operation with known coefficients. For B, choose finite full-rank evaluations of each supplied curve as above, so their errors are controlled by its sup norm. In any fixed finite-dimensional target norm, absolute errors at most $\delta$ per used scalar therefore give at most $C_{\rm grid,menu}\delta$ error. Known normalization factors merely change the coefficients. This is recovery of the target, not necessarily of the entries or phases of $H$.
\end{proof}

\section{Sharp optimized budgets on a known equispaced grid}
Let the given grid be $s_i=a+i\Delta$, $i=0,\ldots,N-1$, $N\ge2$, $\Delta>0$, with $0<a<a+(N-1)\Delta<S$. Fix $c_0\in(0,S)$; all other centres may be chosen anywhere in $(0,S)$, with no minimum separation. The positive gaps are $D_k=k\Delta$, $1\le k\le N-1$, and $n_k=N-k$.

\begin{theorem}[Sharp centre--boost budget]\label{thm:budget}
For recovery of the entire positive reflected vector, there exists a predetermined design on this known grid with $m$ centres (including $c_0$) and $p$ target-boost scalars exactly when
\[
 \boxed{\mathrm A:\ 3m+p\ge N, \qquad
        \mathrm B:\ 4m+p\ge N+1.}
\]
If desired, all target boosts can be chosen in $[0,T]$ for any $T>0$. The count does not guarantee recovery for arbitrary prescribed tags, nor is it necessarily optimal for one particular bin.
\end{theorem}
\begin{proof}
Write $d_{\rm A}=2m$, $d_{\rm B}=3m-1$, the largest possible sizes of the translate sets, and $K_X=\max(0,N-d_X-1)$. For $1\le k\le K_X$ we have $n_k>d_X$, so \eqref{eq:resolved} requires a target hit to resolve such a gap. A hit occurs exactly when $c_l=c_0\pm k\Delta/2$; a non-target reflected row at $c_l-D_k/2$ cannot hit the target. Each of the $m-1$ other centres can therefore hit at most one such positive gap. Whatever the collisions or the centre design, the number of unresolved gaps obeys
\[
 u\ge \max(0,K_X-m+1)=
 \begin{cases}
 (N-3m)_+, & X=\mathrm A,\\
 (N-4m+1)_+, & X=\mathrm B,
 \end{cases}
 \qquad x_+=\max(0,x).
\]

This lower bound is attained. Let $r=\min(m-1,K_X)$. Choose a side of $c_0$ of length at least $S/2$, and put $r$ centres at distances $k\Delta/2$, $1\le k\le r$, on that side. They are legal since $(N-1)\Delta<S$. Put any remaining centres on the same side at distinct distances strictly between $0$ and $\Delta/4$, which is also legal. The first $r$ positive gaps are resolved by target hits. For every $k>r$ the total span of the centres is strictly less than $k\Delta/2$: if $r\ge1$ it is $r\Delta/2$, and otherwise it is less than $\Delta/4$. Hence the translated classes $\{c_l\}$ and $\{c_l-D_k\}$ lie in disjoint intervals, and in B the additional class $\{c_l-D_k/2:l\ne0\}$ lies in an intermediate interval disjoint from both. All within-class arguments are distinct. Thus there are exactly $d_X$ rows for $k>r$ and no further hits. The unresolved set is exactly $r<k\le K_X$ and has cardinality $K_X-r$. This covers $r=0$, $m=1$ and an empty unresolved set.

By Theorem~\ref{thm:rank}, $p\ge u$ is necessary. Conversely after the attaining centre design, if $u=0$ no target boost is needed. If $u>0$, select $u$ tags $\eta_l=l\tau$, $0\le l<u$, choosing $\tau>0$ small enough that $\tau D_{N-1}/(2\pi)<\pi$ and $(u-1)\tau\le T$. The numbers $x_D=\cos(\tau D/(2\pi))$, $D\in\mathcal V$, are distinct. The rows are the evaluations of the Chebyshev polynomials $T_l(x_D)$, a degree-ordered basis of polynomials of degree less than $u$. Their square evaluation matrix is invertible by polynomial interpolation. Any additional tags cannot decrease rank. This proves the exact budget conditions, with the sole zero tag sufficient when $u=1$.
\end{proof}
In particular, even with a fixed positive boost cap small legal tags suffice in exact arithmetic, though the resulting inverse may be severely ill-conditioned. If zero is prohibited one can use a full-rank evaluation set in an open positive interval by cosine independence. If zero is known, its scalar is included in $p$; no free extra dimension is assumed. B supplies complete non-target reflected curves, not just $m-1$ extra scalars, and the two budgets are not equal-scalar-count comparisons. The fixed-menu criterion also covers nonequispaced grids, restricted centre access, repeated boosts and translate collisions; the simple optimized count need not hold under those changes. When $p=0$, identification of the full vector means $u=0$, whereas an individual bin may already be determined whenever its unresolved weight vector is zero.

\section{Scope and exact boundaries}
Theorem~\ref{thm:alias} concerns exact nonidentifiability for finite prescribed centre and target boost menus when the grid is chosen after the menu; Theorems~\ref{thm:rank} and \ref{thm:budget} instead address the grid known first. It is not a counterexample against all target-centre boosts. Indeed, on a fixed finite common grid a difference of reflected curves is a finite cosine sum with distinct nonnegative gaps. If it vanishes on an interval it vanishes identically by real analyticity. Evaluating its even derivatives at zero through order $2(n-1)$, where $n$ is the number of distinct nonnegative gaps, gives a Vandermonde matrix in their distinct squared gaps, including zero if present. Hence all reflected coefficients coincide. Nor do we claim an alias on every separately fixed finite spectrum: the exact fixed-grid rank criterion decides such a claim. We do not treat designs chosen adaptively from the data. If it is possible to move the centre according to the observed gap, the exact recovery identity \eqref{eq:shift} describes how extra data can avoid this obstruction.

The model retains the exact Gaussian and Boltzmann transition factors of Ref.~\cite{ch}, but the unknown matrix elements can differ between the two models. If the full matrix $H$ and weights were known, the overlap would be determined; knowledge of a jointly resolved initial--final-area transition record would also remove this particular ambiguity. The argument uses a fixed Gaussian width and does not treat protocols in which width varies with centre, such as the primary's later entropy integration prescription. A positive finite cut and arbitrary bounded shear-transition matrix do not, by themselves, derive physical clock restriction or ensure the matrix is a gravitational shear. The class here is not an identified pair of different pure-state extensions of one common fixed source. In particular the actual relative $S$-matrix matching condition (4.27) and the gluing and state-uniqueness question of Sec.~7.1 impose further requirements not proved or refuted by our construction. Our result identifies a specific finite-record information deficit under an exact retained reflection weighting, together with an explicit additional calibration that recovers the desired coefficient.

The private companion reproducibility archive preserves both research and independent audit originals. Four independent/original exact diagnostics in the companion archive check ordered transition records, exponential root products, Gaussian maximal minors with rational Taylor enclosures, centre counts, translate collisions and shared-vertex realizations. The proofs above do not depend on those finite examples.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}